\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{navy}{HTML}{18374A}
\definecolor{teal}{HTML}{006F68}
\definecolor{gray}{HTML}{4A6170}
\definecolor{pale}{HTML}{E8F4F2}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Row and column information in random queen placements},pdfauthor={Gabriel Arellano (project contributor)}}
\usepackage{mathtools}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\newcommand{\HH}{\mathcal H}

\newtheorem{corollary}{Corollary}
\newcommand{\focus}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{navy}\sffamily #1}}\endgroup\par\medskip}
\newcommand{\parttitle}[1]{\par\bigskip\noindent{\color{navy}\sffamily\Large\bfseries #1}\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\repo}{https://github.com/gabrielareto/queens-lab}
\newcommand{\rev}{db22a53360a2f74380dd8644102a1102e18f3d2c}
\newcommand{\file}[2]{\href{\repo/blob/\rev/#1}{#2}}
\newcommand{\code}[2]{\href{\repo/tree/\rev/#1}{#2}}
\begin{document}
\color{navy}
{\noindent\sffamily\bfseries\fontsize{24.88}{28}\selectfont Row and column information\\in random queen placements\par}
\medskip
\noindent{\sffamily\large Gabriel Arellano}\quad{\small\sffamily Project contributor\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-3990-5344}{ORCID 0000-0003-3990-5344}\enspace$\cdot$\enspace
\href{https://scholar.google.es/citations?user=aUp3K7wAAAAJ&hl=es}{Google Scholar}}
\par\noindent{\small\sffamily AI-generated arguments, code and text. See \hyperref[credits]{contributions and verification}.}
\medskip

\noindent\textbf{Abstract.}
Place $k$ nonattacking queens uniformly on the ordinary board of side $n$.
Suppose the occupied rows and columns are known. Each occupied row reports
a symbol determined by its queen's cell, and each occupied column makes
a possibly different report. We give the exponential rate of the shortest lists
capturing a fixed fraction strictly between zero and one of the paired reports, for arbitrary
fixed alphabets and $k\to\infty$, $k\le n$. Conditional information per queen
concentrates exponentially about a sum of two single-cell entropies computed
from a concave program. Periodic Latin colourings of order $d$ give rate
$2\log d$ at every density. The argument also applies to perfect matchings
with the entropy-scale count, including toroidal queens and certain Latin
transversals.

\parttitle{1\quad What can be predicted?}
A queen on a black square can attack along diagonals only on black squares.
This makes it useful to record, for each occupied row and each occupied
column, the colour of the queen there. For $n$ queens these two binary words
index a product decomposition used in Webb's computation \cite{Webb}.
Could a small selection of the most productive pairs account for most
solutions?

\focus{For every fixed $\varepsilon>0$, any list of at most
$4^k e^{-\varepsilon k}$ pairs captures only an exponentially small fraction
of ordinary $k$-queen placements. The list can be chosen separately for
each pair of occupied axis sets, even using exact frequencies.}

This is a statement about retaining explicit report pairs. An algorithm may
aggregate many pairs in a single operation. Even for a full board the two
reports have exactly the same number of black entries. The theorem concerns
exponential rates and allows substantial savings at smaller scales.

Our main result also gives the rate for biased observations. The main obstacle
is that knowing all the row reports changes the set of possible column reports.
We first control likelihoods of row reports by random exposure. That comparison
then transfers a concentration bound from an independent experiment to the
actual row reports. The proof uses a second, finer smoothing scale for this
transfer. Sections 3--5 establish the counting estimates, Sections 6--7 the
information bound, and Sections 8--9 the applications.
\newpage
\parttitle{2\quad The information and list theorems}
Index both axes from $0$ to $n-1$. A placement is an unordered set of $k$
cells with no repeated $i,j,i+j,i-j$ within their respective families.
Symmetric images count separately. Write $Q=Q(k,n)$ for the number.
Let $R,C$ be the occupied rows and columns. For fixed alphabet sizes $a,b$
and arbitrary deterministic arrays
$f(i,j)\in[a]$, $g(i,j)\in[b]$, record $X_i=f(i,j)$ in each occupied
row and $Y_j=g(i,j)$ in each occupied column, in increasing axis order.
The arrays may depend on $n,k$. Put $A=(R,C)$ and $Z=(X,Y)$.

For $H(x)=-x\log x$ with $H(0)=0$, use natural logarithms and write
$\HH(p)=\sum H(p_i)$ for the entropy of a probability vector. For a cell $e$
let $L(e)$ be its four lines, including singleton diagonals. Define
\begin{equation}\label{F}
 F=\max\left\{\sum_e H(w_e)+\sum_\ell H(s_\ell)-3k\right\},
 \quad \sum_e w_e=k,\quad s_\ell=1-\sum_{e:\ell\in L(e)}w_e,\quad w,s\ge0 .
\end{equation}
Use the unique maximizing $w$, set $\pi=w/k$, and denote its unnormalized
row and column loads by $u_i=\sum_j w_{ij}$ and $v_j=\sum_i w_{ij}$.
With a \emph{single} cell drawn from $\pi$, let $p_i$ be the law of $f$
given its row $i$, and $q_j$ the law of $g$ given its column $j$. Define
\begin{equation}\label{rate}
 h=\sum_i (u_i/k)\HH(p_i)+\sum_j (v_j/k)\HH(q_j).
\end{equation}
These auxiliary probabilities need not equal the true cell marginals.

\begin{theorem}[Two reports]\label{info}
For each $\varepsilon>0$ there are $c>0,k_0$ depending only on
$a,b,\varepsilon$ such that for $n\ge k\ge k_0$,
\[
 \Prb\left(\left|-k^{-1}\log\Prb(Z\mid A)-h\right|>\varepsilon\right)
 \le e^{-ck}.
\]
The inner probability is evaluated at the sampled reports and axes. In
particular $\HH(Z\mid A)=kh+o(k)$ and $I(X;Y\mid A)=o(k)$.
\end{theorem}

\begin{corollary}[List size]\label{lists}
A list of size at most $e^{k(h-\varepsilon)}$ per axis pair has exponentially
small success probability. Some lists of size at most $e^{k(h+\varepsilon)}$
per pair have exponentially small failure probability.
\end{corollary}
\begin{proof}
Off the low-information event each atom has conditional mass at most
$e^{-k(h-\varepsilon/2)}$. Sum over the list and average over axes. Conversely
keep all atoms of mass at least $e^{-k(h+\varepsilon)}$ for each pair.
For the entropy assertion, an event of probability $r$ contributes at most
$r\log((ab)^k/r)$ to expected information, by conditioning on each axis
pair and concavity. Apply the result also with either report constant and
subtract to obtain the mutual information bound.
\end{proof}
\newpage
\parttitle{3\quad From the concave program to cell weights}
We give details since uniform bounds on the weights will matter for highly
uneven reporting rules. All estimates below concern sufficiently large $n$.

\begin{lemma}\label{regular}
Uniformly in $1\le k\le n$, the optimizer in \eqref{F} satisfies
\[
 w_{ij}\asymp k/n^2,\qquad s_{\rm diagonal}\asymp1,\qquad
 s_{\rm axis}\asymp (n-k)/n\quad(k<n).
\]
Here comparability is by positive absolute constants.
\end{lemma}
\begin{proof}
Strict concavity gives uniqueness on the compact feasible set. At $k<n$
uniform weights are interior. At $k=n$ the axes are saturated. Mix the
uniform weights with a permutation matrix avoiding both longest diagonals,
giving the matrix weight $1/n^2$. Such a permutation exists by Hall's theorem
since the allowed graph has minimum degree at least $n-2\ge n/2$.
Each shorter diagonal starts with load at most $1-1/n$ and gains at most
$(n-1)/n^2$, so its load stays below one.
Mixing toward this point and using the infinite right derivative
at zero excludes any unforced zero at the optimum.

Stationarity, symmetry under transposition and the axis constraints give
positive factors $a_i$ with
\begin{equation}\label{mult}
 w_{ij}=(k/n^2)a_i a_j s^+_{i+j}s^-_{i-j}.
\end{equation}
For $k<n$, $a_i$ is proportional to the row slack. For $k=n$, the factors
are exponentials of axis multipliers, which can be symmetrized. Here $s^+,s^-$
denote the two diagonal families. For every other feasible array $w'$ the
loss in the objective is exactly
\begin{equation}\label{loss}
 \sum_e w'_e\log(w'_e/w_e)+\sum_\ell s'_\ell\log(s'_\ell/s_\ell).
\end{equation}
Indeed, the linear terms cancel by stationarity. Omit forced zeros. Each
sum, even each slack family, is nonnegative by fixed total mass.

Comparison with uniform $w'$ costs $O(n)$ since its cell entropy is maximal
and there are fewer than $6n$ lines. Thus
$\sum_{\rm diag}s'_\ell(-\log s_\ell)=O(n)$.
Outside $4\delta n+O(1)$ central diagonals $s'_\ell\ge\delta$.
Choosing $\delta$ small and then $c_0>0$ small, fewer than $n/8$ diagonals
have $s_\ell<c_0$.

Sort the factors increasingly and let $B$ be the one of rank
$\lceil3n/4\rceil$. The loads are nonincreasing in this order. The first
three quarters on each axis contain at least $3k/4$ of the mass each.
Their intersection contains at least $k/2$ and at most $kB^2$, hence
$B\ge1/\sqrt2$. In a row of largest factor, at least $n/8$ columns have
factor at least $B$ and both diagonal slacks at least $c_0$. Its load is
at most $k/n$, bounding $\max a_i\le 8/(Bc_0^2)$. The minimum factor row
has load at least $k/n$, so $\min a_i\ge1/\max a_i$. Finally
$1-s_\ell\le(\max a_i)^2s_\ell$ on diagonals. Equation \eqref{mult}
and the sum of axis slacks now give the claims.
\end{proof}
\newpage
\parttitle{4\quad A weighted exposure bound}
We need the exponential scale only. Fix a positive lower bound on $k/n$.
Write $m_D=|D|-k$ for the number of unoccupied lines in family $D$.
Give labels to the $k$ queens and to $m_D$ distinct vacancy markers in each
family. A marker occupies one unused line of its own family. Every line
now has exactly one owner. The weights of a queen at $e$ and a marker at
$\ell\in D$ are $\pi_e$ and $s_\ell/m_D$ respectively, with empty marker
families omitted. The product for any valid assignment has logarithm
\begin{equation}\label{wt}
 -F-3k-k\log k-\sum_D m_D\log m_D .
\end{equation}
Indeed \eqref{mult} and the proportionality for unsaturated axes make each
line factor appear once. Evaluating the resulting linear sum of log weights
at the fractional incidences $w,s$ gives \eqref{wt}.

Let $\mathcal B$ be any nonempty subfamily of placements. Change the
cell weights to $t_e=O(n^{-2})$, possibly zero, with total $T$, positive
on cells used in $\mathcal B$. For either or both axes whose occupied sets
are prescribed, we may change marker weights to $1/m_D$ on the prescribed
holes and zero elsewhere. Let $L$ be the expected log ratio of modified to original product
weights under the uniform law on $\mathcal B$.
\begin{lemma}\label{exp}
Under these conventions,
\[
 \log|\mathcal B|\le F-L+k\log(T+n^{-1/2})+o(k).
\]
The error is uniform for each fixed bound on $n^2\max t_e$.
\end{lemma}
\begin{proof}
Expose the labelled objects of a uniform assignment in independent random
priority order. Conditional entropy plus expected log weight of each choice
is bounded by the log of the available weight, by Gibbs' inequality.
Given the final assignment and remaining priority fraction $x$ for one
queen, an alternative cell with four distinct other owners survives with
probability $x^4$. Two distinct cells share at most one line. The cells
incident to the queen's own lines and the actual $k$ queen positions
are the only exceptions, of total weight $O(1/n)$. Thus Jensen bounds
the contribution by
\[
 \int_0^1\log(Tx^4+C/n)\,dx
 \le \log(T+n^{-1/2})-4+O(n^{-1/8}).
\]
Factor out $(T+n^{-1/2})x^4$ and integrate $\log(1+Cn^{-1/2}x^{-4})$
by scaling. For a marker the integrand is bounded by $\log(x+1/m_D)$,
giving $-1+O(\log(m_D+1)/m_D)$ after integration.
The assignment entropy is $\log|\mathcal B|+\log k!+\sum_D\log m_D!$.
Add \eqref{wt} and $L$ to it and apply Stirling. The linear terms cancel.
\end{proof}
The unmodified bound gives $\log Q\le F+o(k)$. This random-order argument
uses the entropy method of \cite{Rad,Lur,Sim}. See also \cite{DDK} for
one-sided saturation in hypergraphs.
\newpage
\parttitle{5\quad The matching lower bound}
\begin{proposition}\label{sandwich}
Along any sequence with $k/n$ bounded below by a positive constant,
$\log Q=F+o(k)$.
\end{proposition}
\noindent\textbf{Space away from saturation.}
First take $k\le(1-\eta)n$ for fixed $\eta>0$. We prove the lower bound by
the entropy of a random sequential placement. Write
\[
 d_\ell=n\sum_{e:\ell\in L(e)}\pi_e,\qquad h_\ell(j)=1-jd_\ell/n.
\]
All $d_\ell$ are bounded, and $h_\ell(j)\ge s_\ell\gg_\eta1$ for $j\le k$.
After $j$ steps let $B_\ell$ indicate an unused line, and put
\[
 M_S=\prod_{\ell\in S}\frac{B_\ell}{h_\ell(j)},\quad
 W=\sum_e\pi_e M_{L(e)},\quad
 W_\ell=n\sum_{e:\ell\in L(e)}\pi_e M_{L(e)\setminus\{\ell\}} .
\]
At step $j+1$ choose cell $e$ with probability $\pi_e M_{L(e)}/D$ where
$D=\max(W,1/2)$. Mark its lines used. Any remaining probability gives a
null step that only advances the clock.

\textbf{Concentration.}
For two states at distance $b'$ in line indicators, $W$, any fixed $W_\ell$
and the law of the next cell or null choice in total variation change by $O_\eta(b'/n)$.
For $W$ a line touches at most $n$ cells. For $W_\ell$ the factor for
$\ell$ is absent and every other line meets it at most once.
The denominators are bounded away from zero. Under maximal coupling,
equal choices do not increase distance, while unequal choices increase it
by at most eight. Expected distance after one step is at most
$(1+C_\eta/n)b'$. Iterating for at most $n$ steps costs a constant.
Thus the conditional expectations at any fixed future time of $W$ or
$W_\ell$ after two possible next outcomes differ by $O_\eta(1/n)$.
The associated Doob martingale has increments of this order. Azuma gives
standard deviations $O_\eta(n^{-1/2})$ and exponentially small tails for
any fixed deviation.

\textbf{Means.}
Set $b_S(j)=\E\prod_{\ell\in S} B_\ell$, $H_S(j)=\prod_{\ell\in S}h_\ell(j)$.
Let $\Delta_j$ be the largest absolute difference between these over all
subsets of the lines of one cell, allowing any cell. Then
\[
 |\E W-1|+\max_\ell|\E W_\ell-d_\ell|=O_\eta(\Delta_j),\qquad
 \max_\ell\E|W_\ell/D-d_\ell|=O_\eta(\Delta_j+n^{-1/2}).
\]
The first estimate follows by substitution. For the second use concentration
and $|D-1|\le |W-1|$. On states with $S$ still unused the chance of hitting
it next is
$\sum_{\ell\in S}W_\ell/(nh_\ell(j)D)+O_\eta(n^{-2})$.
A simultaneous hit of two specified lines requires one specified cell.
\newpage
\parttitle{5.1\quad Counting trajectories and filling the last rows}
Multiply the last probability by the survival indicator and take expectations.
Replacing $W_\ell/D$ by $d_\ell$ costs $O_\eta(\Delta_j/n+n^{-3/2})$
in the recurrence. The product $H_S(j)$ has the same update factor
$1-\sum_{\ell\in S}d_\ell/(nh_\ell(j))$ up to $O_\eta(n^{-2})$.
Thus
\[
 \Delta_{j+1}\le(1+C_\eta/n)\Delta_j+C_\eta n^{-3/2}.
\]
Iteration from zero gives $O_\eta(n^{-1/2})$ uniformly. In particular
$W<1/2$ has probability $e^{-\Omega_\eta(n)}$. The unconditional
probability of choosing each $e$ at a given step is
$\pi_e(1+O_\eta(n^{-1/2}))$, since $M_{L(e)}$ is bounded, its mean is
$1+O_\eta(n^{-1/2})$ and $\E|1/D-1|=O_\eta(n^{-1/2})$.

A chosen cell contributes $-\log\pi_e+\sum_{\ell\in L(e)}\log h_\ell(j)+\log D$
to path information. Drop the nonnegative null-step contributions. Since
$\E|\log D|=O_\eta(n^{-1/2})$, the entropy of the path is at least
\[
 k\HH(\pi)+\sum_\ell\sum_{j<k}(d_\ell/n)\log h_\ell(j)
 -O_\eta(\sqrt n\log n)
 \ \ge\ k\HH(\pi)+\sum_\ell H(s_\ell)-4k-o(n).
\]
The decreasing functions give left sums at least their integrals, equal
per line to $H(s_\ell)-(1-s_\ell)$. Paths with a null step have exponentially
small total mass and support at most $(n^2+1)^k$. Splitting off that event,
the entropy is at most $\log(k!Q)+o(1)$ since the remaining paths order
a legal set. Stirling proves the lower bound.

\textbf{Saturation.} For $k=n$, spread $w_{ij}/n$ uniformly on its cell in
the centred unit square. The margins are uniform. Each projected diagonal
density interpolates the discrete loads linearly with endpoint values zero
at $-1,1$, by the triangular projection of each little square. The density
never exceeds one. Thus this is a queenon in the sense of \cite{Sim}.
With Lebesgue reference measure, its entropy functional there is the integral
of $H$ of the cell density plus the two integrals of $H$ of one minus the
projected densities, minus three. The first is $\sum H(w_e)/n-\log n$.
The other two together are at least $\sum_{\rm diag} H(s_\ell)/n$ by
concavity. Simkin's variational maximum $-\alpha$ and counting theorem
therefore give $F_{n,n}\le n\log n-\alpha n=\log Q(n,n)+o(n)$.

For $m=n-k=o(n)$ positive, add $(1-u_i)(1-v_j)/m$ to $w_{ij}$.
Axis loads become one. Diagonal increases are $O(m/n)$ by Lemma~\ref{regular}.
Cell entropy gains $m\log n+O(m)$ by the derivative on entries comparable
to $1/n$. Diagonal entropy changes by $O(m)$ and each axis family loses
$m\log(n/m)+O(m)$. Thus $F_{k,n}\le F_{n,n}-m\log n+2m\log(n/m)+O(m)$.
Deleting $m$ queens gives $Q(k,n)\ge Q(n,n)\binom nm/m!$ since at most $m!$
completions are possible. The logarithm has the same adjustment up to $O(m)$.
Together the cases prove Proposition~\ref{sandwich} by subsequences.
\newpage
\parttitle{6\quad Information at positive density}
Assume again $k/n$ bounded below. For $\delta>0$ define
$p_i^\delta(s)=(p_i(s)+\delta)/(1+a\delta)$ and $q_j^\delta$ analogously.
Given axes $A$ use the product reference
\[
 P_\delta(Z\mid A)=\prod_{i\in R}p_i^\delta(X_i)\prod_{j\in C}q_j^\delta(Y_j).
\]
The negative log sums the bounded cell function
$\phi_{ij}=-\log(p_i^\delta(f(i,j))q_j^\delta(g(i,j)))$.
For $h_\delta=\E_\pi\phi$,
$0\le h_\delta-h\le\log((1+a\delta)(1+b\delta))$ by relative entropy
and the pointwise ratios.

\textbf{Reference information concentrates.}
For any uniformly bounded cell statistic $l$ and fixed $\lambda$, take
$t_e=\pi_e e^{\lambda l_e}$ in Lemma~\ref{exp}. On the subfamily with
$\sum l_e\ge k(\E_\pi l+\xi)$ and for $\lambda>0$, Proposition~\ref{sandwich}
bounds the log probability divided by $k$ by
\[
 \log \E_\pi e^{\lambda l}-\lambda(\E_\pi l+\xi)+o(1)
 \le -\lambda\xi+O_l(\lambda^2)+o(1).
\]
Take $\lambda$ small and repeat for $-l$. In particular
$-k^{-1}\log P_\delta(Z\mid A)$ lies within any fixed tolerance of $h_\delta$
off an exponentially small event.

\textbf{Point probabilities.}
Let $B_R$ be the probability of the exact set $R$ under independent
Bernoulli variables of means $u_i$, and similarly $B_C$ with means $v_j$.
For fixed $R,C,X,Y$, allow cells only in
\[
 E=\{(i,j)\in R\times C:f(i,j)=X_i,\ g(i,j)=Y_j\}.
\]
Use the prescribed marker weights on both axes and set
\[
 t_{ij}=\frac{\pi_{ij}\one_E(i,j)}
 {u_i v_j p_i^\delta(X_i)q_j^\delta(Y_j)},\qquad T=\sum t_{ij},
\]
interpreting entries outside $E$ as zero. They are $O_\delta(n^{-2})$.
Each occupied axis contributes its inverse load and inverse report probability
to the ratio in Lemma~\ref{exp}. Each empty axis contributes its inverse slack.
Thus, uniformly,
\begin{equation}\label{joint}
 \Prb(A,Z)\le B_R B_C P_\delta(Z\mid A)\, e^{o(k)}
 (T+n^{-1/2})^k .
\end{equation}
For rows alone, smooth at a separate scale $\gamma>0$. Omit the column
restrictions and column reweighting. The total weight is then at most
$\sum_{i\in R}p_i(X_i)/(k p_i^\gamma(X_i))\le1+a\gamma$. Hence
\begin{equation}\label{row}
 \Prb(R,X)\le B_R\prod_{i\in R}p_i^\gamma(X_i)\,
 e^{o(k)}(1+a\gamma)^k .
\end{equation}
\newpage
\parttitle{6.1\quad Transferring a typical row report}
Under an auxiliary law choose the rows independently with probabilities
$u_i$, giving selected row $i$ an independent symbol of law $p_i^\gamma$,
$0<\gamma\le\delta$. This law allows any number of rows. For each column
$j$ and symbol $y$ put
\[
 U_{jy}=\sum_{\substack{i\in R:\,X_i=f(i,j)\\g(i,j)=y}}
 \frac{\pi_{ij}}{u_i v_j p_i^\delta(X_i)},\qquad
 V=\sum_{j,y}\left(U_{jy}-(1+a\delta)q_j(y)/k\right)_+ .
\]
The ratio $p_i^\gamma(s)/p_i^\delta(s)$ is at most $1+a\delta$.
Taking expectation therefore gives $\E U_{jy}\le (1+a\delta)q_j(y)/k$.
Each sum consists of independent terms bounded by $O_\delta(n^{-2})$,
so its variance is $O_\delta(n^{-3})$. Thus $\E V=O_\delta(n^{-1/2})$.
Changing the outcome of one row changes $V$ by $O_\delta(1/n)$ since
there are $n$ cells on the row. The bounded differences inequality gives
\[
 \Prb_{\rm aux}(V>\tau)\le e^{-c(\delta,\tau)n}
\]
for fixed $\tau>0$ and all sufficiently large $n$. The positive constant
is independent of $\gamma\le\delta$ (the density bound is fixed).
Sum \eqref{row} on this event with $|R|=k$. Choosing
$\log(1+a\gamma)<c(\delta,\tau)/2$ shows that the same event is
exponentially rare under the actual law.

On $V\le\tau$ we have \emph{simultaneously} for all $C,Y$ with $|C|=k$
\[
 T=\sum_{j\in C}\frac{U_{j,Y_j}}{q_j^\delta(Y_j)}
 \le(1+a\delta)(1+b\delta)+(1+b\delta)\tau/\delta .
\]
We can take $\delta$ small and then $\tau$ small enough to make this
bound as close to one as desired. Only then choose $\gamma$ in the
row comparison. This order avoids paying a fixed exponential loss
larger than the concentration exponent.

\textbf{From joint to conditional.}
Except on a set of actual probability at most $e^{-\xi k}$, the sampled
axes satisfy $\Prb(A)\ge e^{-\xi k} B_R B_C$ by summation.
By \eqref{joint}, for any fixed $\xi>0$, choosing the preceding bound
on $T$ below $e^\xi$ yields
\[
 e^{-\xi k}P_\delta(Z\mid A)\le \Prb(Z\mid A)
 \le e^{3\xi k}P_\delta(Z\mid A)
\]
outside an exponentially small event. The left inequality follows by
summing $P_\delta$ over violating atoms on each pair of axes. Take
$\xi<\varepsilon/6$, $h_\delta-h<\xi$ and reference information tolerance
$\xi$. This proves the information statement at positive density.
\newpage

\parttitle{7\quad Sparse placements}
Suppose $k\to\infty$ and $k/n\to0$. Let $\nu$ be uniform on cells. In
\eqref{F}, slack entropy is at most $4k$. At uniform weights it is at
least $4k-4k^2/n$, since $x-x^2\le H(1-x)\le x$ and each load there
is at most $k/n$. Optimality implies
$kD_{\rm KL}(\pi\Vert\nu)\le4k^2/n$, so $\|\pi-\nu\|_1=o(1)$ by Pinsker.

Draw $k$ cells independently under $\nu$. Conditional on legality their
unordered set has exactly the desired law. Each selected cell forbids
at most $4n$ cells, including itself, so the probability of legality is at
least $\prod_{j<k}(1-4j/n)=\exp(-O(k^2/n))$. Thus events of probability
$e^{-\Omega(k)}$ stay exponentially rare. This applies to deviation of the
average of $\phi$ from $h_\delta$ by a fixed tolerance, since it is bounded
for fixed $\delta$, has mean $h_\delta+o(1)$ and the draws are independent.

Write the draws as $(r_l,c_l)$ with reports $x_l,y_l$. Even for repetitions
define
\[
 T_*=\frac{1}{k^2}\sum_{l,m=1}^k
 \frac{\one\{f(r_l,c_m)=x_l,\ g(r_l,c_m)=y_m\}}
 {p_{r_l}^\delta(x_l)q_{c_m}^\delta(y_m)}.
\]
Changing one draw changes $T_*$ by $O_\delta(1/k)$. The diagonal terms
contribute $O_\delta(1/k)$. For $l\ne m$ replace $\nu^2$ by $\pi^2$ in
the expectation, at cost $o_\delta(1)$ by boundedness. Given the cross
indices $r_l,c_m$, the two symbols then have independent laws
$p_{r_l},q_{c_m}$. Thus $\E T_*\le(1+a\delta)(1+b\delta)+o_\delta(1)$.
Bounded differences and the same conditioning prove the needed upper
tail estimate.

\textbf{Why the cross terms suffice.}
Given distinct row and column sets in the rook experiment (condition
only on no axis repeats), the pairing is a uniform permutation. For fixed
reports, $T_*$ is the mass of its allowed $k$ by $k$ matrix with weights
$1/(k^2p_i^\delta(X_i)q_j^\delta(Y_j))$ on allowed cells. Label the
$k$ rooks. Each permitted permutation has $k!$ orders and product weight
$k^{-2k}/P_\delta(Z\mid A)$. Random exposure as in Lemma~\ref{exp}
bounds expected available mass by $T_* x^2+O_\delta(1/k)$. Integrate
and subtract $2\log k!$ for the labelling and permutation denominator.
This gives
\[
 \Prb_{\rm rook}(Z\mid A)\le P_\delta(Z\mid A)e^{o(k)}
 (T_*+k^{-1/2})^k .
\]
Under the legal law the event $\Prb_{\rm rook}(\text{legal}\mid A)<e^{-\xi k}$
has probability at most $e^{-\xi k}/\Prb_{\rm rook}(\text{legal})=e^{-\xi k+o(k)}$.
Divide by that conditional legality probability on the complement, then
finish as in Section 6.1. Failure of a uniform exponent would give a sequence
with log failure probability divided by $k$ tending to zero. A converging
subsequence of $k/n$ contradicts either this section or Section 6.
\newpage
\parttitle{8\quad Balance, examples and a boundary}
\textbf{The exact balance criterion.} The gap $\log(ab)-h$ is the sum of
the mean divergences of $p_i,q_j$ from their respective uniform laws, with
weights $u_i/k,v_j/k$. By Pinsker and uniform continuity on the two fixed
simplices it tends to zero exactly when the corresponding mean absolute
discrepancies tend to zero. This is equivalent to requiring lists of
size $(ab)^k\exp(-o(k))$ in exponential order for any fixed success fraction
in $(0,1)$, by Corollary~\ref{lists}. A nonvanishing gap permits exponential
savings along a subsequence.

\begin{corollary}\label{periodic}
If each row of $f$ and each column of $g$ repeats a balanced word of fixed
period (the words may differ), then $h=\log(ab)+o(1)$ uniformly in density.
In particular $f=g=L(i\bmod d,j\bmod d)$ for any fixed Latin square $L$
of order $d$ gives $h=2\log d+o(1)$.
\end{corollary}
\begin{proof}
At positive density shift all columns cyclically by one. The cell and
axis entropy sums stay fixed. Comparing with a cyclic shift of the
$2n-1$ diagonal labels in each direction, each load differs by $O(1/n)$.
Indeed the column crossing the seam contributes at most one cell per
diagonal, and the extreme line has length one. Thus feasibility persists
by Lemma~\ref{regular} and the loss is $O(1)$ by smoothness of the slack
terms there. By \eqref{loss} and Pinsker the shifted $\pi$ differs in
$\ell^1$ by $O(k^{-1/2})$. Average the first period's shifts. Within
each row every complete period has the prescribed frequencies, and the
seam strip has mass $O(1/n)$. Hence the sum over rows of absolute errors
in symbol masses tends to zero. Shift rows for the other report. In the
sparse case use $\|\pi-\nu\|_1=o(1)$ directly.
\end{proof}

\textbf{Why equal raw frequencies do not suffice.}
Simkin's limiting queenon $\mu$ is nonuniform, since its entropy is
$-\alpha>-2$ whereas the uniform density gives $-2$ \cite{Sim}. There
are half-length unions $I,J$ of intervals on an even grid with
$\mu(I\times J)\ne1/4$. Otherwise on every even grid the difference
from uniform mass would pair to zero with every outer product of half-set
indicators. Those indicators span by taking pairwise differences and
sums, forcing uniformity on all grids. Take sides divisible by the grid
order. Mark a cell 1 when membership of its row in $I$ agrees with that
of its column in $J$, using cell centres. Each row and column is exactly
balanced. By convergence to $\mu$ and null grid boundaries the observed
fraction of ones on full boards converges in probability to
$2\mu(I\times J)\ne1/2$. Taking both reports equal to this marking, a
list requiring just this fixed direction of bias by half the limiting
deviation has size at most $4^n e^{-cn}$ by the binomial tail bound,
yet success tends to one.
\newpage
\parttitle{9\quad Beyond the ordinary board}
\begin{theorem}\label{other}
Give the $n^2$ cells $r$ labels each, one in each of $r$ parts of size
$n$, including row and column, with fixed $r\ge2$. Suppose distinct cells
share at most one label. If the number $N$ of sets using every label
once satisfies
\[
 \log N=n\log n-(r-1)n+o(n),
\]
then for a uniform such set Theorem~\ref{info} and Corollary~\ref{lists} hold with $k=n$,
$\pi_{ij}=n^{-2}$ and deterministic axes. The exponential estimates
hold along that sequence. The onset can also depend on $r$ and the count error sequence.
\end{theorem}
\begin{proof}
Every label has degree $n$ since at most one cell in each row can have
a specified extra label, and the total in its part is $n^2$.
There are no vacancy markers. In the exposure bound at most $rn+n$
exceptional cells touch the current choice's labels or belong to the
actual matching. All others require $r$ distinct later owners. Thus
the integrated logarithm is at most
$\log(T+n^{-1/2})-r+o(1)$ by the same scaling with power $r$.
An ordered matching has base log weight $-2n\log n$ and the labelling
adds $\log n!$ to the entropy. Hence the upper bound before tilting is
$n\log n-(r-1)n+o(n)$. The hypothesis supplies precisely the lower bound
needed in Section 6. Equations \eqref{joint} and \eqref{row} and their
concentration proof apply verbatim with $u_i=v_j=B_R=B_C=1$.
\end{proof}
\textbf{Examples.}
For permutations ($r=2$), Stirling suffices. For a Latin square add
the symbol as a third label. A perfect matching is a transversal.
For cyclic squares of odd order the count in \cite[Theorem 1.2]{EMM}
is for ordered additive triples and must be divided by $n!$.
This gives $(e^{-1/2}+o(1))(n!)^2/n^{n-1}$ transversals.
For a uniform random Latin square, \cite[Theorem 1.1]{EMM2} gives
$(e^{-1/2}+o(1))(n!)^2/n^n$ with high probability. Both suffice by
Stirling. In the random example first fix a square in the high probability
class, then sample a uniform transversal. The estimate is uniform over
systems with a common $o(n)$ count error bound.

For toroidal queens use $i+j,i-j$ modulo $n$. On $n\equiv1,5\bmod6$,
two common diagonal labels force equality since 2 is invertible.
Bowtell and Keevash \cite[Theorem 1.2]{BK} give the required count for
$r=4$. For example, on any of these systems, reporting the other
endpoint modulo three at each endpoint costs $2\log3$ nats per cell
to first order. This limits explicit lists even when the reports need
not define a decomposition of the counting problem.

\textbf{Scope.} A count hypothesis at the correct exponential scale is
essential to this deduction. General Latin squares may lack transversals.
Results on matchings summed over sizes, such as \cite{Lee}, address a
different probability law. No relative asymptotic for $Q$ is used or inferred.
\newpage
\phantomsection\label{credits}
\parttitle{Contributions, AI use and verification}
\noindent\textbf{Gabriel Arellano.}
Arellano initiated a probabilistic study of queen placements by allowing
repeated independent draws and classifying coincidences as failures.
He asked whether Peter Allen Webb's computations for different sequences
shared a useful method. After the separation by square colour was identified,
Arellano specifically asked whether it was an instance of a more general
hidden property. He required all $k\le n$, a full-board test, scrutiny of
exponential enumeration and a separate assessment of transferable uses.
The question led to testing lists chosen with full knowledge of the axes.
Sampling with replacement survives directly in Section 7.

\textbf{Technical development.}
OpenAI's ChatGPT derived the mathematical arguments, produced the code
and wrote this text. The 26 December project note treated periodic Latin
colours using fractional loads, vacancy markers, exposure and a comparison
with random rooks. In this revision ChatGPT agents replaced an auxiliary
conditioned process by the recursion for $\Delta_j$, separated row and
column observations, derived the smoothed information rate and tested its
limits using the nonuniform queenon. The second smoothing parameter in
Section 6.1 addresses a loss in transferring a concentration bound. The
extension to other perfect matchings uses published counting theorems.
Webb's computation motivates the binary reports. Simkin supplies the
endpoint and the limiting measure. Neither earlier work is attributed
the general information statement here.

\textbf{Limits.}
The \file{lean/MaskLists.lean}{Lean proofs} cover the two finite list
inequalities for rational probabilities and cutoffs. The finite rational
probabilities admit the same threshold splits as real cutoffs by choosing
a rational between adjacent values, keeping equality when attained.
The concentration, asymptotics and interpretation are outside Lean.
The \code{results/signals}{checks and provenance} share AI provenance.
No independent human verification is documented. Arellano is the project
contact. Historical model versions, costs and runtime are incompletely
recorded. We make no priority claim.

\end{document}